\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{url}
\usepackage{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{pdflscape}
\usepackage{listings}
\usepackage{caption}
\usepackage{float}
\usepackage{hhline}

\hypersetup{
 colorlinks=true,
 linkcolor=blue!45!black,
 citecolor=blue!45!black,
 urlcolor=blue!45!black,
 pdftitle={Dyadic Coalescence Classes and Terminal-Vector Ticker Tapes},
 pdfauthor={Karl Frinkle}
}
\allowdisplaybreaks
\setlist[itemize]{leftmargin=1.5em,itemsep=0.15em,topsep=0.3em}
\setlist[enumerate]{leftmargin=1.8em,itemsep=0.18em,topsep=0.3em}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb N}
\newcommand{\W}{\mathbb W}
\newcommand{\class}[1]{\mathcal{#1}}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\definecolor{purple2}{rgb}{0.4,0.0,0.4}
\newsavebox\ltmcbox

\def\a{\nobreak\hspace{.10em}}

\newcolumntype{L}[1]{>{\raggedright\let\newline\\\arraybackslash\hspace{0pt}}m{#1}}
\newcolumntype{C}[1]{>{\centering\let\newline\\\arraybackslash\hspace{0pt}}m{#1}}
\newcolumntype{R}[1]{>{\raggedleft\let\newline\\\arraybackslash\hspace{0pt}}m{#1}}

\title{\textbf{On Dyadic Coalescence Classes and Terminal-Vector Ticker Tapes of the Collatz Map}}
\author{Karl Frinkle}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We study synchronous coalescence under the ordinary Collatz map through affine states indexed by dyadic residue classes. A terminal affine vector identifies families whose trajectories meet after the same number of steps. We prove that uniformly bounded repeating coalescence families have a power-of-two least additive spacing, that terminal-vector classes do not cross dyadic block boundaries, and that classes in positive blocks have equal extended Collatz heights without assuming convergence of every orbit. Retaining one integer per class gives a ticker tape with the fewest retained integers permitted by this identification. We also establish a no-splitting rule across depths and deduce that the proportion of retained entries cannot increase with depth. Computed class counts through depth 37 illustrate the construction.
\end{abstract}


\section{Introduction}\label{sec:intro}

For the ordinary Collatz map, integers in different residue classes can
follow distinct initial paths and then meet at the same iterate. If that
meeting occurs before either orbit reaches $1$, the two integers have the
same Collatz height. A finite calculation with affine expressions can
certify such meetings simultaneously for infinitely many translated inputs.

The dyadic setting is natural: finite parity information is determined by
congruences modulo powers of two, and the corresponding iterates admit
affine descriptions \cite{Terras1976}. Garner constructed consecutive
equal-height families using parity vectors \cite{Garner1985}; related
families and trajectory coincidences have been studied subsequently
\cite{Gao1993,EliaTucker2015,LaDue2018}. Coalescence and residue-class
information have also been used computationally to eliminate redundant
trajectory calculations in class-record searches; in particular, Scollo
exploited congruence-class sieving and finite parity prefixes determined
modulo powers of two \cite{Scollo2007}. The $2$-adic conjugacy viewpoint
provides another setting for this organization \cite{BernsteinLagarias1996}.

We first prove a dyadic spacing theorem for repeating, synchronously
coalescing families. We then associate a terminal affine vector to each
integer in a dyadic block and use equality of these vectors to define
coalescence classes. The classes repeat in each block without crossing its
boundaries. On positive blocks, their members have equal extended heights,
whether or not those heights are finite. A binary \emph{ticker tape} retains
the least member of every class; we establish its minimum cardinality among
tapes based on this equivalence relation. Finally, we show how classes
inherit across successive dyadic depths and report finite class counts.

The cardinality statement is relative to terminal-vector equivalence; it
does not assert that all equal-height integers are identified. The proofs
do not assume the Collatz conjecture.

\section{Collatz heights and dyadic blocks}\label{sec:Definitions}
\subsection{Trajectories and heights}

\begin{definition}[Ordinary Collatz map]\label{def:CollatzDef}
The ordinary Collatz map $C\colon\N\to\N$ is
\begin{equation}\label{eqn:ColFunc}
C(n)=
\begin{cases}
n/2, & n\equiv0\pmod2,\\
3n+1, & n\equiv1\pmod2.
\end{cases}
\end{equation}
The \emph{trajectory} or \emph{orbit} of $n$ is the sequence $n,C(n),C^2(n),\ldots$, where $C^j$ is the $j$-fold iterate of $C$.
\end{definition}

\begin{definition}[Collatz Height]\label{def:CollatzHeight}
The \emph{Collatz height} of $n\in\N$ is defined as
\[
H(n)=\min\{j\geq0:C^j(n)=1\},
\]
with $H(n)=\infty$ if the trajectory does not reach $1$.  When $H(n)$ is finite, the finite sequence
\[
n,C(n),\ldots,C^{H(n)}(n)=1
\]
is the \emph{first-arrival trajectory} of $n$.
\end{definition}

We use $c+\infty=\infty$ for finite $c$. The extended height permits the results below to be stated without assuming the Collatz conjecture.

\subsection{Synchronous coalescence families}

\begin{definition}[Coalescence and Preterminal Coalescence]
Let $X=\{n_1,\ldots,n_m\}\subset\N$.  The members of $X$ \emph{coalesce at step $c$} if
\[
C^c(n_1)=\cdots=C^c(n_m).
\]
The least such $c$, when it exists, is the \emph{coalescence step}.  The meeting is \emph{preterminal} if
\[
c\leq\min_{1\leq i\leq m}H(n_i),
\]
so the common point is reached no later than any member first reaches $1$.
\end{definition}

Preterminal coalescence forces equality of extended heights. Indeed, if the common point is $z$, then
\[
H(n_i)=c+H(z),\qquad 1\leq i\leq m.
\]

\begin{definition}[Parameterized Coalescence Family]
Let $a\geq1$ and let $R=\{r_1,\ldots,r_m\}\subset\N$ be a fixed \emph{finite offset set}, and set
\[
ak+R:=\{ak+r_1,\ldots,ak+r_m\},\qquad k\in\W.
\]
This is a \emph{uniformly bounded coalescence family} if there is an $L\in\W$ such that, for every $k\in\W$, its members coalesce simultaneously at some step $c_k\leq L$.  If every such meeting is preterminal, it is a \emph{uniformly bounded preterminal coalescence family}.  A family with two offsets is called a \emph{pair}; one with three offsets is called a \emph{triple}.
\end{definition}

%For example, the familiar pair is written unambiguously as
%\[
%8k+\{12,13\}=\{8k+12,8k+13\},\qquad k\in\W.
%\]
%The same notation applies without modification to triples and larger groups.

\subsection{Dyadic cylinders, blocks, and shells}

Fix $K\in\W$ and set $P=2^K$.

\begin{definition}[Discrete Dyadic Cylinder]
For $0\leq r<P$, the \emph{discrete dyadic cylinder of depth $K$ and residue
$r$} is
\[
D_K(r)=\{n\in\W:n\equiv r\pmod{2^K}\} =\{r+q2^K:q\in\W\}.
\]
At fixed depth these cylinders form the disjoint partition
\[
\W=\bigsqcup_{r=0}^{2^K-1}D_K(r),
\]
and refinement from depth $K$ to $K+1$ is given by
\[
D_K(r)=D_{K+1}(r)\sqcup D_{K+1}(r+2^K).
\]
\end{definition}

\begin{example}[Dyadic Cylinders at Depth Two]
At depth $K=2$, the modulus is $2^2=4$, and
\[
\begin{aligned}
D_2(0)&=\{0,4,8,12,\ldots\},\\
D_2(1)&=\{1,5,9,13,\ldots\},\\
D_2(2)&=\{2,6,10,14,\ldots\},\\
D_2(3)&=\{3,7,11,15,\ldots\}.
\end{aligned}
\]
Every whole number occurs in one of these four sets. Therefore,
\[
\W = D_2(0)\sqcup D_2(1)\sqcup D_2(2)\sqcup D_2(3).
\]
\end{example}

\begin{definition}[Dyadic Block and Shell]
For $q\in\W$, the $q$th \emph{dyadic block of depth $K$} is
\[
I_{K,q}=[q2^K,(q+1)2^K)\cap\W.
\]
The \emph{dyadic shell at level $K$} is
\[
\mathcal S_K=[2^K,2^{K+1})\cap\W=I_{K,1}.
\]
It contains one representative $2^K+r$ from every depth-$K$ cylinder $D_K(r)$.  Intervals are half-open unless stated otherwise.
\end{definition}

\begin{example}[Depth Three]
At depth $K=3$,
\[
D_3(4)=\{4,12,20,28,\ldots\},
\qquad
D_2(0)=D_3(0)\sqcup D_3(4),
\]
while the shell is
\[
\mathcal S_3=I_{3,1}=\{8,9,10,11,12,13,14,15\}.
\]
In particular, $12=8+4$ is the shell representative of $D_3(4)$.
\end{example}

\section{Dyadic spacing of coalescence families}

The most common example of a Collatz pair is given by the family $8k+\{12,13\}$.  To see that this set does indeed satisfy the requirements of being a uniformly bounded preterminal coalescence family, we simply compute the first three steps in the orbit of each: 
\[
\begin{aligned}
8k+12 &\to  4k+6   \to  2k+3   \to  6k+10,\\
8k+13 & \to 24k+40  \to 12k+20   \to  6k+10. 
\end{aligned}
\]
Thus $8k+\{12,13\}$ is a uniformly bounded preterminal coalescence family, with coalescence step $3$ for every $k\in\W$, i.e. $H(8k+12)=H(8k+13)$ for all $k\in\W$.

\begin{definition}[Admissible and Least Additive Spacing]
For a fixed offset set $R$, a positive integer $d$ is an \emph{admissible additive spacing} if $dk+R$, $k\in\W$, is a uniformly bounded coalescence family.  If such a spacing exists, its least positive value is the \emph{least additive spacing} for $R$.
\end{definition}

\begin{theorem}[Dyadic Least-Spacing Theorem]\label{thm:dyadic-spacing}
Let $R=\{r_1,\ldots,r_m\}\subset\N$.  If $a$ is the least additive spacing for $R$, then $a=2^T$ for some $T\in\W$.
\end{theorem}

\begin{proof}
Let $a=2^Tq$, where $q$ is odd, and put $P=2^T$. Let $L$ be a uniform upper bound on the number of steps required for coalescence. We shall prove that $P$ is an admissible additive spacing.

Let $j\in\W$ denote the index of a candidate group $Pj+R=\{Pj+r_1,\ldots,Pj+r_m\}$. Decompose $j$ uniquely as
\[
j=s+2^Lt, \qquad 0\leq s<2^L, \qquad t\in\W.
\]
Fix $s$ and an offset $r_i$, and define $x_i(t)=P(s+2^Lt)+r_i$. For any two whole numbers $t,t'\in\W$, we have $x_i(t)-x_i(t')=P2^L(t-t')$, and hence $x_i(t)\equiv x_i(t')\pmod{2^L}$.

More generally, if $u\equiv v\pmod{2^h}$ for some $h\geq1$, then $u$ and $v$ have the same parity. If they are even, then
\[
C(u)=\frac{u}{2}\equiv\frac{v}{2}=C(v)\pmod{2^{h-1}},
\]
while if they are odd, then
\[
C(u)=3u+1\equiv3v+1=C(v)\pmod{2^h},
\]
and therefore also modulo $2^{h-1}$. Applying this observation successively gives
\[
C^d\bigl(x_i(t)\bigr) \equiv C^d\bigl(x_i(t')\bigr) \pmod{2^{L-d}}
\]
for every $0\leq d<L$. In particular, the two trajectories have the same parity at steps $0,1,\ldots,L-1$. Thus, during their first $L$ steps, the same sequence of the maps $x \mapsto x/2$ and  $x \mapsto 3x+1$ is applied.

Since $t$ and $t'$ were arbitrary, for fixed $s$ and $i$, the trajectories beginning at the integers
\[
P(s+2^Lt)+r_i, \qquad t\in\W,
\]
follow the same sequence of even and odd cases during their first $L$ Collatz steps. Therefore, for each fixed $c\leq L$, the value
\[
C^c\bigl(P(s+2^Lt)+r_i\bigr)
\]
is obtained by applying a fixed composition of the affine maps $x \mapsto x/2$ and  $x \mapsto 3x+1$ to the affine expression $P2^Lt+(Ps+r_i)$. A fixed composition of affine maps is affine. Hence there exist constants $\alpha_{s,i,c}$ and $\beta_{s,i,c}$, independent of $t$, such that
\[
C^c\bigl(P(s+2^Lt)+r_i\bigr) = \alpha_{s,i,c}t+\beta_{s,i,c}
\]
for every $t\in\W$.

The originally assumed family can be written as $ak+R=P(qk)+R$ for $k\in\W$. Thus, among the candidate groups $Pj+R$, those whose indices have the form $j=qk$ are already known to coalesce after at most $L$ steps.

Because $q$ is odd, it is relatively prime to $2^L$ and therefore has a multiplicative inverse modulo $2^L$. Multiplication by $q$ consequently permutes the residue classes modulo $2^L$: as $k$ runs through a complete set of residues modulo $2^L$, so does $qk$. In particular, for each $s\in\{0,1,\ldots,2^L-1\}$, there are infinitely many $k\in\W$ satisfying $qk\equiv s\pmod{2^L}$. For each such $k$, there is a unique $t\in\W$ such that $qk=s+2^Lt$. Now fix $s$. Each of the corresponding groups $P(s+2^Lt)+R$ coalesces after at most $L$ steps. Thus, there are only $L+1$ possible values for the number of steps to coalescence, namely $0,1,\ldots,L$. It follows that some value $c_s\leq L$ is the number of steps to coalescence for infinitely many of these groups.

For every $i$, define
\[
F_{s,i}(t) = C^{c_s}\bigl(P(s+2^Lt)+r_i\bigr) - C^{c_s}\bigl(P(s+2^Lt)+r_1\bigr).
\]
By the preceding argument, $F_{s,i}(t)$ is an affine function of $t$. Moreover, for infinitely many values of $t$, the corresponding group coalesces after $c_s$ steps. Therefore, $F_{s,i}(t)=0$ for infinitely many distinct values of $t$. An affine function that vanishes at infinitely many distinct values must vanish identically. Hence
\[
C^{c_s}\bigl(P(s+2^Lt)+r_i\bigr) = C^{c_s}\bigl(P(s+2^Lt)+r_1\bigr)
\]
for every $t\in\W$ and every $i$.

It follows that $Pj+R$ coalesces whenever $j\equiv s\pmod{2^L}$. Since $s$ was arbitrary, $Pj+R$ coalesces for every $j\in\W$. Moreover, the number of steps required for coalescence is at most $L$. Therefore, $P$ is an admissible additive spacing for $R$.

Since $a$ is the least admissible additive spacing, the admissibility of $P$ gives $a\leq P$. On the other hand, $a=2^Tq=Pq$, so $P\mid a$ and therefore $P\leq a$. Consequently, $a=P=2^T$, as required.
\end{proof}

\begin{example}[Least Spacing of the Smallest Pair]
Consider the offset set $R=\{12,13\}$. The family
\[
8k+R=\{8k+12,8k+13\}, \qquad k\in\W,
\]
is admissible because
\[
\begin{aligned}
8k+12 & \to 4k+6 \to 2k+3 \to 6k+10,\\
8k+13 & \to 24k+40 \to 12k+20 \to 6k+10.
\end{aligned}
\]
Thus, the two members coalesce after three steps for every $k\in\W$.

We now show that $8$ is the least admissible additive spacing for $R$. By Theorem~\ref{thm:dyadic-spacing}, the least spacing must be a power of two. Since $8$ is admissible, the only possible smaller spacings are $1$, $2$, or $4$.  Each of these candidate spacings produces the group $\{16,17\}$ at an appropriate index:
\[
\begin{aligned}
1\cdot4+\{12,13\}&=\{16,17\},\\
2\cdot2+\{12,13\}&=\{16,17\},\\
4\cdot1+\{12,13\}&=\{16,17\}.
\end{aligned}
\]
It therefore suffices to show that $16$ and $17$ never agree after the same number of Collatz steps.

Their trajectories begin
\[
16 \to 8 \to 4 \to 2 \to 1 \to 4 \to 2 \to 1 \to \cdots
\]
and
\[
17 \to 52 \to 26 \to 13 \to 40 \to 20 \to 10 \to 5 \to 16 \to \cdots.
\]
The corresponding values at steps $0,1,\ldots,7$ are distinct. Moreover,
\[
C^8(17)=16,
\]
so, for every $n\in\W$,
\[
C^{n+8}(17)=C^n(16).
\]
Thus the trajectory of $17$ eventually follows the trajectory of $16$ with a displacement of eight steps.

The trajectory of $16$ eventually enters the cycle $1 \to 4 \to 2 \to 1$, which has length $3$. A displacement of eight steps is not a whole number of turns around this cycle because $8\not\equiv0\pmod3$. Consequently, the trajectories of $16$ and $17$ never contain the same value at the same step. Hence the group $\{16,17\}$ does not coalesce synchronously, and none of the spacings $1$, $2$, or $4$ is admissible for $R$. Therefore, the least additive spacing for $\{12,13\}$ is $8$.
\end{example}

The preceding example concerns a pair of consecutive offsets, but terminal-vector classes are not restricted to pairs. They may contain three or more integers, and their members need not be consecutive. The first examples already occur at depth $5$, where the additive spacing is $2^5=32$.

\begin{example}[Consecutive and nonconsecutive triples at depth five]
Order the coalescence classes in the depth-$5$ shell by their least offset. The first consecutive triple is $32k+\{36,37,38\}$ and its trajectories satisfy
\[
\begin{aligned}
32k+36 &\to16k+18 \to8k+9 \to24k+28 \to12k+14 \to6k+7 \to18k+22 \to9k+11,\\
32k+37 &\to96k+112 \to48k+56 \to24k+28 \to12k+14 \to6k+7 \to18k+22 \to9k+11,\\
32k+38 &\to16k+19 \to48k+58 \to24k+29 \to72k+88 \to36k+44 \to18k+22 \to9k+11.
\end{aligned}
\]
Thus all three members coalesce after seven steps to the common affine expression $9k+11$.

The first nonconsecutive triple follows shortly thereafter: $32k+\{48,52,53\}$. Its trajectories are
\[
\begin{aligned}
32k+48 &\to16k+24 \to8k+12 \to4k+6 \to2k+3 \to6k+10 \to3k+5,\\
32k+52 &\to16k+26 \to8k+13 \to24k+40 \to12k+20 \to6k+10 \to3k+5,\\
32k+53 &\to96k+160 \to48k+80 \to24k+40 \to12k+20 \to6k+10 \to3k+5.
\end{aligned}
\]
These three members coalesce after six steps to $3k+5$.

The first triple shows that a coalescence class may contain more than two consecutive integers. The second shows that the offsets in a coalescence class need not be consecutive. The set notation $2^Kk+R$ handles consecutive pairs, larger consecutive groups, and nonconsecutive groups uniformly.
\end{example}

The dyadic-spacing result identifies the natural scale on which repeating coalescence families occur, but it does not yet provide an efficient way to determine which offsets belong to the same family. Finite parity prefixes modulo powers of two have previously been used to precompute affine multi-step Collatz maps in computational searches \cite{Scollo2007}. Here the affine calculation serves a different purpose: it is continued until the dyadic coefficient becomes odd, and the resulting terminal affine vector is used as a certificate for synchronous coalescence. For that purpose, we now encode the first $K$ divisions by $2$ in a symbolic affine calculation. The resulting terminal affine vector gives a computable identifier for offsets whose trajectories reach the same affine state after the same number of Collatz steps. This supplies the equivalence relation used to construct the ticker tape.

\section{Terminal affine vectors}\label{subsec:terminal-vectors}

Fix $K\geq1$ and put $P=2^K$. For each offset $x\in\W$, consider the family of integers  $Pn+x$, for $n\in\W$. After $j$ symbolic Collatz steps, an ordered pair $\bigl(A_j(x),B_j(x)\bigr)$ represents the affine expression $A_j(x)n+B_j(x)$. Here, $A_j(x)$ is the coefficient of $n$, and $B_j(x)$ is the constant term.

Before any Collatz steps are applied, the expression is $Pn+x$. Its coefficient of $n$ is $P$, and its constant term is $x$. We therefore define $A_0(x)=P$ and $B_0(x)=x$, or, equivalently, $\bigl(A_0(x),B_0(x)\bigr)=(P,x)$.

While $A_j(x)$ is even, perform one \emph{symbolic Collatz step}:
\[
\bigl(A_{j+1}(x),B_{j+1}(x)\bigr)
=
\begin{cases}
\bigl(A_j(x)/2,B_j(x)/2\bigr),
   & B_j(x)\equiv0\pmod2,\\[1mm]
\bigl(3A_j(x),3B_j(x)+1\bigr),
   & B_j(x)\equiv1\pmod2.
\end{cases}
\]

As long as $A_j(x)$ is even, the parity of $A_j(x)n+B_j(x)$ is determined entirely by $B_j(x)$ and is therefore independent of $n$. Consequently, the same Collatz rule applies simultaneously to every member of the family. Thus, the displayed affine-state formula represents one ordinary Collatz step applied simultaneously to every integer $A_j(x)n+B_j(x)$, with $n\in\W$.

If $B_j(x)$ is odd, the odd Collatz rule gives $B_{j+1}(x)=3B_j(x)+1$, which is even. Moreover, $A_{j+1}(x)=3A_j(x)$ is still even. Therefore, an application of the odd rule is necessarily followed by an application of the even rule.

Initially, $A_0(x)=2^K$. Each application of the even rule divides the coefficient by $2$, whereas an application of the odd rule multiplies it by $3$ and does not change the number of factors of $2$ dividing it. Consequently, $K$ applications of the even rule are required before the coefficient becomes odd and the symbolic Collatz process terminates.

The preceding construction produces a finite sequence of affine states
\[
\bigl(A_0(x),B_0(x)\bigr), \bigl(A_1(x),B_1(x)\bigr),\ldots
\]
that ends when its first component becomes odd.

\begin{definition}[Terminal Affine Vector]
Let $\ell_K(x)$ denote the number of symbolic Collatz steps required for the coefficient $A_j(x)$ to become odd. Equivalently, $\ell_K(x)$ is the least nonnegative integer such that $A_{\ell_K(x)}(x)$ is odd.

The \emph{terminal affine vector of $x$ at depth $K$} is
\[
\Phi_K(x) = \bigl(A_K^*(x),B_K^*(x)\bigr) := \bigl(A_{\ell_K(x)}(x),B_{\ell_K(x)}(x)\bigr).
\]
The components $A_K^*(x)$ and $B_K^*(x)$ are called the \emph{terminal slope} and \emph{terminal constant}, respectively.
\end{definition}

\begin{lemma}[Affine-State Identity]\label{lem:symbolic-correctness}
For every $n\in\W$ and every $0\leq j\leq\ell_K(x)$, we have $C^j(Pn+x)=A_j(x)n+B_j(x)$.

\end{lemma}

\begin{proof}
At $j=0$, the definition of the initial affine state gives
\[
A_0(x)n+B_0(x)=Pn+x=C^0(Pn+x).
\]
Now suppose that $C^j(Pn+x)=A_j(x)n+B_j(x)$ for some $j<\ell_K(x)$. Since $j<\ell_K(x)$, the definition of $\ell_K(x)$ implies that $A_j(x)$ is even. Therefore,
\[
A_j(x)n+B_j(x)\equiv B_j(x)\pmod2.
\]

If $B_j(x)$ is even, then $A_j(x)n+B_j(x)$ is even, so the even Collatz rule gives
\[
\begin{aligned}
C^{j+1}(Pn+x) & = \frac{A_j(x)n+B_j(x)}{2}\\
              & = \frac{A_j(x)}{2}n+\frac{B_j(x)}{2}\\
              & = A_{j+1}(x)n+B_{j+1}(x).
\end{aligned}
\]

If $B_j(x)$ is odd, then $A_j(x)n+B_j(x)$ is odd, so the odd Collatz rule gives
\[
\begin{aligned}
C^{j+1}(Pn+x) & = 3\bigl(A_j(x)n+B_j(x)\bigr)+1\\
              & = 3A_j(x)n+\bigl(3B_j(x)+1\bigr)\\
              & = A_{j+1}(x)n+B_{j+1}(x).
\end{aligned}
\]

Thus the identity at step $j$ implies the identity at step $j+1$. Induction proves the result for every $0\leq j\leq\ell_K(x)$.
\end{proof}

\begin{lemma}[Terminal Slope and Step Count]\label{lem:slope-count}
Let $o_K(x)$ denote the number of applications of the odd Collatz rule during the $\ell_K(x)$ symbolic Collatz steps. Then
\[
A_K^*(x)=3^{o_K(x)} \quad \text{ and } \quad \ell_K(x)=K+o_K(x)\leq2K.
\]
Consequently, equality of terminal slopes implies equality of the numbers of symbolic Collatz steps.
\end{lemma}

\begin{proof}
The initial coefficient is \(A_0(x)=2^K\). Each even Collatz step divides the coefficient by \(2\), and \(K\) such steps occur before the coefficient becomes odd. Each odd Collatz step multiplies the coefficient by \(3\). Therefore, after all \(\ell_K(x)\) symbolic Collatz steps, the coefficient is
\[
A_K^*(x) = \frac{2^K3^{o_K(x)}}{2^K} = 3^{o_K(x)}.
\]

The total number of symbolic Collatz steps is the sum of the even and odd steps. Hence
\[
\ell_K(x)=K+o_K(x).
\]
Every odd step is followed immediately by an even step. Since \(K\) even steps occur, we have \(o_K(x)\leq K\). Therefore,
\[
\ell_K(x)=K+o_K(x)\leq2K.
\]

Finally, if two terminal slopes are equal, then $3^{o_K(x)}=3^{o_K(y)}$, so $o_K(x)=o_K(y)$. It follows that
\[
\ell_K(x)=K+o_K(x)=K+o_K(y)=\ell_K(y).
\]
Thus equal terminal slopes imply equal numbers of symbolic Collatz steps.
\end{proof}

\begin{definition}[Terminal-Vector Equivalence]
For $x,y\in\W$, set
\[
x\sim_K y
\quad\Longleftrightarrow\quad
\Phi_K(x)=\Phi_K(y).
\]
The equivalence classes determined by $\sim_K$ are called the
\emph{$K$-terminal-vector classes}.
\end{definition}

Thus, two offsets $x$ and $y$ are terminal-vector equivalent at depth $K$ when their symbolic Collatz calculations end with the same terminal slope and the same terminal constant. By Lemma~\ref{lem:slope-count}, equality of their terminal slopes also implies that the two calculations contain the same number of  Collatz steps. Consequently, the families $2^Kn+x$ and $2^Kn+y$ reach the same affine expression after the same number of Collatz steps for every $n\in\W$.

\begin{example}[A Terminal-Vector Class at Depth Three]
Let $K=3$, so that $P=2^3=8$. For the offsets $4$ and $5$, the affine states evolve as follows:
\[
\begin{aligned}
(8,4) & \to(4,2) \to(2,1) \to(6,4) \to(3,2),\\
(8,5) & \to(24,16) \to(12,8) \to(6,4) \to(3,2).
\end{aligned}
\]
Therefore, $\Phi_3(4)=\Phi_3(5)=(3,2)$, and hence $4\sim_3 5$. Equivalently, for every $n\in\W$, $C^4(8n+4)=3n+2=C^4(8n+5)$.

In this example, the two affine states first become equal after three steps, at $(6,4)$, and then continue together for one additional step to the terminal affine vector $(3,2)$. Thus, terminal-vector equivalence records equality of the terminal affine states; the first coalescence may occur at an earlier step.
\end{example}

\begin{proposition}[Soundness]\label{prop:soundness}
If $x\sim_Ky$, then for some common $\ell$ and affine expression $An+B$,
\[
C^\ell(Pn+x)=An+B=C^\ell(Pn+y)
\]
for every $n\in\W$.
\end{proposition}

\begin{proof}
Equality of terminal vectors gives the same $A$ and $B$; equality of terminal slopes gives the same number of symbolic Collatz steps by Lemma~\ref{lem:slope-count}. The conclusion follows from Lemma~\ref{lem:symbolic-correctness}.
\end{proof}

\begin{example}[Triple Classes at Depth Five]
At depth $K=5$, direct calculation gives
\[
\Phi_5(36)=\Phi_5(37)=\Phi_5(38)=(9,11)
 \quad \text{ and } \quad \Phi_5(48)=\Phi_5(52)=\Phi_5(53)=(3,5).
\]
Thus $\{36,37,38\}$ and $\{48,52,53\}$ are terminal-vector classes at depth $5$. By Proposition~\ref{prop:soundness}, the first class certifies the consecutive coalescence triple $32n+\{36,37,38\}$, while the second certifies the nonconsecutive coalescence triple $32n+\{48,52,53\}$.

\end{example}

\section{Terminal-vector ticker tapes}\label{subsec:NewTTApproach}

The preceding results associate a terminal affine vector $\Phi_K(x)$ with every offset $x$. By Proposition~\ref{prop:soundness}, two offsets having the same terminal affine vector produce families that reach the same affine expression after the same number of Collatz steps. Thus, on any finite dyadic shell, the terminal affine vectors provide computable keys that partition the integers into certified coalescence classes. To represent this partition computationally, we select one integer from each terminal-vector class and record which integers have been selected. A ticker tape provides  this record.

\begin{definition}[Binary Ticker Tape]
For a fixed depth \(K\) and a finite block \(I\subset\mathbb W\), a binary ticker tape is a function $\tau:I\longrightarrow\{0,1\}$. The value \(\tau(x)=1\) means that \(x\) is retained as the representative of its \(K\)-terminal-vector class. The value \(\tau(x)=0\) means that \(x\) is skipped because another retained integer represents the same class. The retained set is $S_\tau=\{x\in I:\tau(x)=1\}$.
\end{definition}

The terminal-vector classes and their least representatives can be computed directly as follows.

\begin{enumerate}[label=\textbf{A\arabic*.}]
\item Choose a depth $K\geq1$, set $P=2^K$, and allocate a tape indexed by
      the dyadic shell $\mathcal S_K=I_{K,1}=[P,2P)\cap\W$.

\item For each $x\in\mathcal S_K$, store the original integer $x$, initialize
      the current affine state as $(A,B)=(P,x)$, and initialize the symbolic Collatz step counter as $c=0$.

\item While $A$ is even, perform one symbolic Collatz step:
      \[
      (A,B)\longmapsto
      \begin{cases}
      (A/2,B/2),&B\equiv0\pmod2,\\[1mm]
      (3A,3B+1),&B\equiv1\pmod2.
      \end{cases}
      \]
      Increase $c$ by one after each symbolic Collatz step. The calculation
      ends when $A$ becomes odd.

\item Group the completed records according to their terminal affine vectors:
      $(A,B)=\Phi_K(x)$. The counter $c$ is not needed to determine whether two records belong
      to the same class because, by Lemma~\ref{lem:slope-count}, the terminal
      slope determines the number of symbolic Collatz steps. The counter is
      nevertheless useful for auditing the calculation for checking the calculation.

\item In each terminal-vector class, retain its least member $x$. Set
      $\tau(x)=1$ for that member and set $\tau(y)=0$ for every other member $y$ of the
      class.
\end{enumerate}

The completed records may be sorted by the key $(A,B)$ or placed in a hash table whose key is the same ordered pair. By Lemma~\ref{lem:slope-count}, each terminal-vector calculation requires at most $2K$ symbolic Collatz steps. Consequently, the total symbolic work is $O(2^K K)$, and the records require $O(2^K)$ memory, apart from the representation costs of the integer coefficients.

Height does not enter the definition of a terminal-vector class. On a positive block, the height compatibility result below follows from the affine states themselves.

\subsection{Coverage and block boundaries}

The algorithm constructs one ticker-tape period from the dyadic shell $\mathcal S_K=[P,2P)\cap\W$, where $P=2^K$. To justify using only this shell, we must determine whether a terminal-vector class can cross a boundary between adjacent blocks of length $P$. We must also determine whether the terminal-vector partition found in one block reappears in every other block.

The next two lemmas provide the required ingredients. The first bounds the constant term relative to the coefficient throughout the terminal-vector calculation. The second describes how the affine states change when an offset is translated by a multiple of $P$.

\begin{lemma}[Affine-State Remainder Bound]
\label{lem:remainder-bound}
Let $0\leq r<P$. Throughout the terminal-vector calculation beginning with the affine state $(P,r)$, $0\leq B_j(r)<A_j(r)$ for every $0\leq j\leq\ell_K(r)$. In particular, if $\Phi_K(r)=\bigl(A(r),B(r)\bigr)$, then $0\leq B(r)<A(r)$.
\end{lemma}

\begin{proof}
At step $0$, we have $0\leq B_0(r)=r<P=A_0(r)$. Suppose that $0\leq B_j(r)<A_j(r)$ at some step before the terminal affine vector is reached.

If $B_j(r)$ is even, then the even Collatz rule gives
\[
A_{j+1}(r)=\frac{A_j(r)}{2},
\qquad
B_{j+1}(r)=\frac{B_j(r)}{2}.
\]
Dividing the preceding inequality by $2$ gives $0\leq B_{j+1}(r)<A_{j+1}(r)$.

If $B_j(r)$ is odd, then $B_j(r)\leq A_j(r)-1$. The odd Collatz rule therefore gives
\[
\begin{aligned}
0 &\leq 3B_j(r)+1\\
  &\leq 3A_j(r)-2\\
  &<3A_j(r).
\end{aligned}
\]
Since $A_{j+1}(r)=3A_j(r)$ and  $B_{j+1}(r)=3B_j(r)+1$, we again obtain $0\leq B_{j+1}(r)<A_{j+1}(r)$. Induction proves the result.
\end{proof}

\begin{lemma}[Block-Translation Covariance]
\label{lem:block-covariance}
Let $q\in\W$ and $0\leq r<P$. If $\Phi_K(r)=\bigl(A(r),B(r)\bigr)$, then $\Phi_K(qP+r) = \bigl(A(r),qA(r)+B(r)\bigr)$. The terminal-vector calculations for $r$ and $qP+r$ apply the same sequence of even and odd Collatz rules and contain the same number of symbolic Collatz steps.
\end{lemma}

\begin{proof}
The initial affine states are $(P,r)$ and $(P,qP+r)$. Thus, at step $0$, the second state has the form $\bigl(A_0(r),qA_0(r)+B_0(r)\bigr)$.

Suppose that, at some step $j$ before termination, the two affine states have the forms $\bigl(A_j(r),B_j(r)\bigr)$ and $\bigl(A_j(r),qA_j(r)+B_j(r)\bigr)$. Because $A_j(r)$ is even, the quantity $qA_j(r)$ is even. Hence $qA_j(r)+B_j(r)\equiv B_j(r)\pmod2$. The two calculations therefore apply the same Collatz rule at step $j$.

If the even rule applies, the second state becomes
\[
\left( \frac{A_j(r)}{2}, q\frac{A_j(r)}{2}+\frac{B_j(r)}{2} \right).
\]
If the odd rule applies, it becomes
\[
\left( 3A_j(r), q\bigl(3A_j(r)\bigr)+3B_j(r)+1 \right).
\]
In either case, the translated form is preserved at the next step.

The coefficients in the two calculations are equal at every step, so they become odd after the same number of symbolic Collatz steps. At that point, the terminal affine states are $\bigl(A(r),B(r)\bigr)$ and $\bigl(A(r),qA(r)+B(r)\bigr)$, which proves the result.
\end{proof}

The remainder bound and translation formula now show that the block containing an offset is determined by its terminal affine vector.

\begin{theorem}[No Crossing and Complete Shell Coverage]
\label{thm:no-crossing}
No $K$-terminal-vector class crosses a boundary at a multiple of $P=2^K$. Suppose
\[
x=qP+r, \qquad y=q'P+s, \qquad 0\leq r,s<P.
\]
If $x\sim_K y$, then $q=q'$. Moreover, for every fixed $q\in\W$,
\[
qP+r\sim_K qP+s \quad\Longleftrightarrow\quad r\sim_K s.
\]
Thus every block of length $P$ contains a translated copy of the same complete terminal-vector partition.
\end{theorem}

\begin{proof}
Suppose that $x\sim_K y$. By Lemma~\ref{lem:block-covariance}, their terminal affine vectors have the forms
\[
\Phi_K(x)=\bigl(A(r),qA(r)+B(r)\bigr) \quad \text{ and } \quad \Phi_K(y)=\bigl(A(s),q'A(s)+B(s)\bigr).
\]
Equality of these vectors gives a common terminal slope $A$ and $qA+B(r)=q'A+B(s)$.

By Lemma~\ref{lem:remainder-bound}, $0\leq B(r)<A$ and  $0\leq B(s)<A$. The displayed equality therefore gives two quotient-remainder representations of the same integer with divisor $A$. Uniqueness of the quotient and remainder implies $q=q'$ and $B(r)=B(s)$. This proves that a terminal-vector class cannot cross a boundary at a multiple of $P$.

For fixed $q$, the equivalence
\[
qP+r\sim_K qP+s \quad\Longleftrightarrow\quad r\sim_K s
\]
now follows from the translation formula in Lemma~\ref{lem:block-covariance}.
\end{proof}

The shell contains a complete copy of the terminal-vector partition. We next relate this partition to Collatz heights.

\begin{corollary}[Height Compatibility]
\label{cor:height-compatibility}
If $q\geq1$ and $qP+r\sim_K qP+s$, then  coalescence is preterminal and $H(qP+r)=H(qP+s)$ as extended heights.
\end{corollary}

\begin{proof}
Let $\ell$ be the common number of symbolic Collatz steps. At every step $j<\ell$, the coefficient $A_j$ is a positive even integer and therefore satisfies $A_j\geq2$. Together with $0\leq B_j<A_j$ and $q\geq1$, this gives $qA_j+B_j\geq2$. Thus neither trajectory reaches $1$ before the common affine state supplied by Proposition~\ref{prop:soundness}. From that common state onward, their trajectories are identical. Therefore, $H(qP+r)=H(qP+s)$, including the possibility that both heights are infinite.
\end{proof}

\begin{example}[No Crossing at Depth Three]
At depth $K=3$, the first shell has the terminal-vector partition
\[
I_{3,1} = \{8\}\sqcup\{9\}\sqcup\{10\}\sqcup\{11\} \sqcup\{12,13\}\sqcup\{14\}\sqcup\{15\}.
\]
The class ${12,13}$ lies four positions after the beginning of the block $I_{3,1}=[8,16)$. In the adjacent block $I_{3,2}=[16,24)$, the integers occupying the same relative positions are ${20,21}$. However,
\[
\Phi_3(12)=\Phi_3(13)=(3,5), \qquad \Phi_3(20)=\Phi_3(21)=(3,8).
\]
Thus ${12,13}$ and ${20,21}$ have the same pattern relative to the beginnings of their respective blocks, but they belong to distinct terminal-vector classes. In particular, they cannot combine across the block boundary at $16$.
\end{example}

\subsection{Minimum retained cardinality}

By Theorem~\ref{thm:no-crossing}, every block $I_{K,q}$ contains a complete copy of the terminal-vector partition. We now ask how many integers must be retained in order to represent every class in this partition. Let
\[
\class{G}_{K,q}=I_{K,q}/\!\sim_K
\]
denote the collection of terminal-vector classes contained in $I_{K,q}$. Since $\sim_K$ is an equivalence relation, these classes are nonempty, pairwise disjoint, and their union is the entire block: $I_{K,q} = \bigsqcup_{G\in\class{G}_{K,q}}G$. Thus every integer in $I_{K,q}$ belongs to one class $G\in\class{G}_{K,q}$.

\begin{definition}[Terminal-Vector Ticker Tape]
A binary tape $\tau:I_{K,q}\longrightarrow\{0,1\}$ is a \emph{$K$-terminal-vector ticker tape} if its retained set $S_\tau=\{x\in I_{K,q}:\tau(x)=1\}$ contains at least one representative from every terminal-vector class. Equivalently, $S_\tau\cap G\neq\varnothing$ for every $G\in\class{G}_{K,q}$, which is the same as requiring that for every $x\in I_{K,q}$, there exists some
$s\in S_\tau$ such that $x\sim_K s$.

\end{definition}

In plain language, the terminal-vector classes form a partition of the integers covered by the ticker tape. The definition requires the tape to retain at least one integer from each part of this partition. Consequently, if an integer $x$ is skipped, then some retained integer $s$ belongs to the same terminal-vector class as $x$ and therefore represents it.

The definition permits a tape to retain more than one integer from the same class. It does not yet require the representative to be unique or to be the least member of its class. The following theorem determines the minimum possible number of retained integers and shows that choosing the least member of every class attains that minimum.

\begin{theorem}[Minimum Possible Number of Retained Integers]
\label{thm:minimum-tape}
Every $K$-terminal-vector ticker tape satisfies $|S_\tau|\geq|\class{G}_{K,q}|$. The retained set
\[
\class{T}_{K,q}=\{\min G:G\in\class{G}_{K,q}\}
\]
attains equality.  Hence it has the minimum possible number of retained integers among ticker tapes obtained by terminal-vector identification at depth $K$.
\end{theorem}

\begin{proof}
A valid tape must meet every equivalence class, so it retains at least one integer per class.  The displayed set retains one, namely the least, from each class and therefore attains the lower bound.
\end{proof}

\begin{example}[The Ticker Tape at Depth Three]
Let $K=3$, so that $P=2^3=8$ and $I_{3,1}=[8,16)\cap\W$. The terminal-vector partition of this block is
\[
\class{G}_{3,1} = \bigl\{ \{8\}, \{9\}, \{10\}, \{11\}, \{12,13\}, \{14\}, \{15\} \bigr\}.
\]
Choosing the least member of each class gives the retained set
\[
\class{T}_{3,1} = \{8,9,10,11,12,14,15\}.
\]
Therefore, in natural order from $8$ through $15$, the corresponding binary
ticker tape is
\[
(1,1,1,1,1,0,1,1).
\]

The only zero occurs at $13$ which indicates that $13$ is skipped because $12$ is the retained representative of the terminal-vector class $\{12,13\}$. Thus the eight integers in the block are represented by seven retained integers.
\end{example}

\begin{example}[The Ticker Tape at Depth Four]
Let $K=4$, so that $P=2^4=16$ and $I_{4,1}=[16,32)\cap\W$. The nonsingleton terminal-vector classes in this block are
\[
\{18,19\}, \qquad \{20,21\}, \qquad \{24,26\}, \qquad \{28,29\}.
\]
Every remaining integer in $I_{4,1}$ forms a singleton class. Consequently, the complete partition is
\[
\begin{aligned}
\class{G}_{4,1} =
\bigl\{ &\{16\}, \{17\}, \{18,19\}, \{20,21\}, \{22\}, \{23\},\\
        &\{24,26\}, \{25\}, \{27\}, \{28,29\}, \{30\}, \{31\} \bigr\}.
\end{aligned}
\]
Choosing the least member of every class gives
\[
\class{T}_{4,1} = \{16,17,18,20,22,23,24,25,27,28,30,31\}.
\]
Therefore, in natural order from $16$ through $31$, the binary ticker tape
is
\[
(1,1,1,0,1,0,1,1,1,1,0,1,1,0,1,1).
\]

The four zeros correspond to the skipped integers $19$, $21$, $26$, and $29$. They are represented, respectively, by $18$, $20$, $24$, $28$. Thus the sixteen integers in the block are represented by twelve retained integers. 

The relation between the depth-$3$ and depth-$4$ tapes can also be seen directly. Repeating the depth-$3$ tape twice across the depth-$4$ block gives
\[
\begin{array}{c@{\qquad}c}
\text{two copies of depth-$3$:} & (1,1,1,1,1,0,1,1,\;1,1,1,1,1,0,1,1), \\[3pt]
\text{depth-$4$:} & (1,1,1,0,1,0,1,1,\;1,1,0,1,1,0,1,1).
\end{array}
\]
The zeros inherited from the repeated depth-$3$ tape occur at $21$ and $29$, and both remain zeros at depth $4$. The finer depth-$4$ partition introduces two additional zeros, at $19$ and $26$. Thus the depth-$4$ ticker tape preserves the skips already certified at depth $3$ while identifying new integers that can also be skipped.

Note that the proportion of retained representatives decreases from $7/8$ at depth $3$ to $12/16=3/4$ at depth $4$. As the computations in Section~\ref{sec:TTStats} show, this proportion continues to decrease throughout the tested range.
\end{example}

\begin{remark}[Starting Point of a Ticker Tape]
A depth-$K$ ticker tape has period $2^K$, but its height guarantee begins at $2^K$. The tape constructed from $I_{K,1}=[2^K,2^{K+1})\cap\W$ may be repeated on the blocks
\[
I_{K,q}=[q2^K,(q+1)2^K)\cap\W,
\qquad q\geq1.
\]
The no-crossing theorem shows that each such block contains a translated copy of the same terminal-vector partition, and Corollary~\ref{cor:height-compatibility} shows that members of the same class have equal extended heights.

The corresponding height guarantee is not valid on the initial block $I_{K,0}=[0,2^K)\cap\W$. Terminal-vector equivalence still partitions that block, but its certified coalescence need not occur before one of the trajectories reaches $1$. Therefore, a zero in the tape cannot automatically be used to skip the corresponding integer below $2^K$.

For example, if the depth-$3$ tape were incorrectly applied to the block $[0,8)$, its zero in the sixth position would cause $5$ to be represented by $4$. Although $4\sim_3 5$, their heights are $H(4)=2$ and $H(5)=5$. They are terminal-vector equivalent, but they do not have equal heights because the trajectory of $4$ reaches $1$ before their synchronized coalescence.

Thus, for its intended use in height computations, a depth-$K$ ticker tape is certified only for integers greater than or equal to $2^K$. The lower endpoint $2^K$ is therefore part of the height guarantee.
\end{remark}

Minimality concerns the number of retained entries under terminal-vector equivalence. Equal-height coincidences outside this equivalence relation may exist.

\section{Inheritance across dyadic depths} \label{subsec:inherited-construction}

The direct construction in Section~\ref{subsec:NewTTApproach} computes the
depth-$K$ terminal-vector partition without reference to earlier depths.
The partition at depth $K$ also constrains the partition at depth $K+1$.

For a finite interval $J_K=[P,3P]\cap\W$, consider the partition into
$K$-terminal-vector classes, together with each class's common vector and
symbolic step count. Heights may also be associated with classes in
positive blocks. We study how these classes give a partition at depth
$K+1$.

The next proposition says that translated classes can merge at the next depth, but cannot split.

\begin{proposition}[Translated Classes Do Not Split] \label{prop:translated-starters}
Let $P=2^K$, let $G$ be contained in a single $K$-terminal-vector class, and let $u\in\W$. Then $G+uP=\{x+uP:x\in G\}$ is contained in a single $(K+1)$-terminal-vector class. Thus, at depth $K+1$, a translated depth-$K$ class may merge with other translated classes, but it cannot split into smaller classes.
\end{proposition}

\begin{proof}
Let $\Phi_K(x)=(A,B)$ be the common terminal affine vector of the members $x\in G$. Since all members of $G$ have the same terminal slope, they also require the same number of symbolic Collatz steps by Lemma~\ref{lem:slope-count}. Denote this common number by $\ell$.

For every \(x\in G\) and every \(n\in\W\), we have $2Pn+(x+uP)=P(2n+u)+x$. Applying the affine-state identity from Lemma~\ref{lem:symbolic-correctness} with the whole-number index \(2n+u\) gives
\[
\begin{aligned}
C^\ell\bigl(2Pn+(x+uP)\bigr)  &=C^\ell\bigl(P(2n+u)+x\bigr)\\
                              &=A(2n+u)+B\\
                              &=2An+(uA+B).
\end{aligned}
\]
The resulting affine expression is independent of the choice of $x\in G$. Therefore, after $\ell$ Collatz steps, every translated family $2Pn+(x+uP)$, for $x\in G$, has reached the same affine state $(2A,uA+B)$.

The coefficient $2A$ is even, so this is not yet a terminal affine state at depth $K+1$. Nevertheless, all members have reached the same affine state. From this point onward, the same even and odd Collatz rules are applied to each family, and the families consequently pass through the same subsequent affine states. They therefore reach the same terminal affine vector at depth $K+1$. Hence $G+uP$ is contained in a single $(K+1)$-terminal-vector class.
\end{proof}

Thus a translated depth-$K$ class is a starter group at depth $K+1$.

Recall that $J_K=[P,3P]\cap\W$ and $J_{K+1}=[2P,6P]\cap\W$. Translating \(J_K\) by \(P\) gives $J_K+P=[2P,4P]\cap\W$, whereas translating it by \(3P\) gives $J_K+3P=[4P,6P]\cap\W$. These translated intervals overlap only at \(4P\). Assigning that integer to the second interval gives the disjoint decomposition
\[
J_{K+1} = \bigl((J_K+P)\setminus\{4P\}\bigr) \mathbin{\dot\cup} (J_K+3P).
\]

Accordingly, every depth-\(K\) class \(G\) in $J_K$ produces two
\emph{starter groups} $G^{(1)}=(G+P)\setminus\{4P\}$ and
$G^{(2)}=G+3P$, with empty starter groups omitted. Because the
depth-$K$ classes partition $J_K$, the resulting nonempty starter
groups partition $J_{K+1}$. By
Proposition~\ref{prop:translated-starters}, each starter group is
contained in a single depth-$(K+1)$ terminal-vector class. Merging
starter groups with equal terminal affine vectors gives the new
partition.

For a starter group containing an even integer, its vector also follows from a depth-$K$ vector by division by two.

\begin{proposition}[Even-Member Inheritance]
\label{prop:even-inheritance}
If $x$ is even, then $\Phi_{K+1}(x)=\Phi_K(x/2)$ and $\ell_{K+1}(x)=1+\ell_K(x/2)$. If the trajectory of $x$ reaches $1$, then also $H(x)=1+H(x/2)$.
\end{proposition}

\begin{proof}
At depth \(K+1\), the initial affine state associated with $x$ is $(2P,x)$. Because $x$ is even, the first symbolic Collatz step applies the even Collatz rule and gives $(2P,x)\longmapsto(P,x/2)$. This is the initial affine state associated with $x/2$ at depth $K$. All remaining symbolic Collatz steps are therefore identical to those in the depth-$K$ terminal-vector calculation for $x/2$. Consequently, $\Phi_{K+1}(x)=\Phi_K(x/2)$ and $\ell_{K+1}(x)=1+\ell_K(x/2)$.

For the ordinary Collatz trajectory, the first step sends $x$ to $x/2$. Thus, whenever the trajectory reaches $1$, $H(x)=1+H(x/2)$.
\end{proof}

Suppose a starter group $G'$ contains an even member $x$. Since
$G'\subseteq J_{K+1}$, its half $x/2$ lies in $J_K$. The vector of
$x$ therefore follows from the depth-$K$ partition. No splitting gives
the vector and symbolic step count of every member of $G'$, while
height compatibility gives their common extended height. If the starter
group has only odd members, one vector calculation for any member
determines the vector of the whole group. Merging starter groups with
the same vector gives the depth-$(K+1)$ partition.

\begin{example}[Inheritance from an Even Member]
At depth $3$, let $G=\{12,13\}$. This depth-$3$ terminal-vector class produces the two depth-$4$ starter groups $G+8=\{20,21\}$ and $G+24=\{36,37\}$. Each starter group contains an even member. Even-member inheritance gives 
\[
\Phi_4(20)=\Phi_3(10)=(3,4) \quad \text{ and } \quad \Phi_4(36)=\Phi_3(18)=(3,7).
\]
Proposition~\ref{prop:translated-starters} extends the first identity from $20$ to $21$, and the second identity from $36$ to $37$. Hence 
\[
\Phi_4(20)=\Phi_4(21)=(3,4) \quad \text{ and } \quad \Phi_4(36)=\Phi_4(37)=(3,7).
\]
The common heights and symbolic step counts are
\[
H(20)=H(21)=7, \ell_4(20)=\ell_4(21)=5 \quad \text{ and } \quad H(36)=H(37)=21, \ell_4(36)=\ell_4(37)=5. 
\]
Thus four depth-$4$ integers are classified from two depth-$3$ vectors.
\end{example}

\begin{theorem}[Nonincreasing retention fraction]\label{thm:retention-monotone}
Let $t_K$ be the number of $K$-terminal-vector classes in
$I_{K,1}=[2^K,2^{K+1})\cap\W$. Then $t_{K+1}\leq 2t_K$.
Consequently $t_{K+1}/2^{K+1}\leq t_K/2^K$.
\end{theorem}

\begin{proof}
Write $P=2^K$. The interval $I_{K+1,1}=[2P,4P)\cap\W$ is
the disjoint union of $I_{K,1}+P$ and $I_{K,1}+2P$. Each of these
translated copies has $t_K$ starter groups. By
Proposition~\ref{prop:translated-starters}, each starter group lies in a
single depth-$(K+1)$ class. Merging starter groups can only reduce the
number of classes, so $t_{K+1}\leq 2t_K$. Dividing by $2P$ gives the
second assertion.
\end{proof}

Since $0\leq t_K/2^K\leq1$, the nonincreasing sequence of retention
fractions has a limit as $K\to\infty$. The theorem does not determine
that limit.

\begin{corollary}[Group count on two blocks and an endpoint]
The number of $K$-terminal-vector classes on the inclusive interval
$J_K=[2^K,3\cdot2^K]\cap\W$ is $2t_K+1$.
\end{corollary}

\begin{proof}
The two complete blocks $I_{K,1}$ and $I_{K,2}$ each have $t_K$
classes by Theorem~\ref{thm:no-crossing}. The endpoint $3\cdot2^K$
belongs to the next block and constitutes one separate class in $J_K$.
\end{proof}

\section{Finite class counts}\label{sec:TTStats}

Table~\ref{tab:TickerTapeStatistics} reports the class count $t_K$
and the proportion $100t_K/2^K$ in the first positive block for
$3\leq K\leq36$. The height column counts distinct finite heights
among the retained representatives in that block; it is descriptive
data and does not enter the terminal-vector classification. The final
column counts classes on $J_K$ and equals $2t_K+1$, as proved above.
The displayed decline in the retention percentage agrees with
Theorem~\ref{thm:retention-monotone}; these finite data do not
determine the value of the limiting fraction.

\begingroup
\small
\hfuzz=1pt
\setlength{\tabcolsep}{2.9pt}

\begin{longtable}{R{0.6cm}R{2.6cm}R{2.6cm}C{2.15cm}R{1.2cm}C{2.25cm}R{2.4cm}}
\caption{Ticker-tape statistics for $3\leq K\leq36$. The column ``Increase in distinct heights''
gives the change in the number of distinct heights from the preceding depth.
\label{tab:TickerTapeStatistics}}\\[-10pt]

\noalign{\medskip}
\hline
 & & & & & & \\[-8pt]
\shortstack{\footnotesize $K$}
&
\shortstack{\footnotesize Ticker tape\\\footnotesize start}
&
\shortstack{\footnotesize Ticker tape\\\footnotesize ones per $2^K$}
&
\shortstack{\footnotesize Percentage\\\footnotesize of ones}
&
\shortstack{\footnotesize Distinct\\\footnotesize heights}
&
\shortstack{\footnotesize Increase in\\\footnotesize distinct heights}
&
\shortstack{\footnotesize Full-table\\\footnotesize groups}
\\ \hhline{=======}
 & & & & & & \\[-10pt]
\endfirsthead

\multicolumn{7}{c}{\tablename~\thetable\ (continued)}\\[4pt]
\hline
 & & & & & & \\[-8pt]
\shortstack{\footnotesize $K$}
&
\shortstack{\footnotesize Ticker tape\\\footnotesize start}
&
\shortstack{\footnotesize Ticker tape\\\footnotesize ones per $2^K$}
&
\shortstack{\footnotesize Percentage\\\footnotesize of ones}
&
\shortstack{\footnotesize Distinct\\\footnotesize heights}
&
\shortstack{\footnotesize Increase in\\\footnotesize distinct heights}
&
\shortstack{\footnotesize Full-table\\\footnotesize groups}
\\ \hhline{=======}
 & & & & & & \\[-10pt]
\endhead

\hline
\multicolumn{7}{r}{Continued on next page}\\
\endfoot

\hline
\endlastfoot

 3 &                 8 &                7 & 87.5000 &   6 &     &                15 \\[2pt]
 4 &                16 &               12 & 75.0000 &  10 &   4 &                25 \\[2pt]
 5 &                32 &               21 & 65.6250 &  16 &   6 &                43 \\[2pt]
 6 &                64 &               38 & 59.3750 &  26 &  10 &                77 \\[2pt]
 7 &               128 &               69 & 53.9063 &  41 &  15 &               139 \\[2pt]
 8 &               256 &              127 & 49.6094 &  53 &  12 &               255 \\[2pt]
 9 &               512 &              235 & 45.8984 &  64 &  11 &               471 \\[2pt]
10 &            1\a024 &              438 & 42.7734 &  74 &  10 &               877 \\[2pt]
11 &            2\a048 &              819 & 39.9902 &  85 &  11 &            1\a639 \\[2pt]
12 &            4\a096 &           1\a535 & 37.4756 & 101 &  16 &            3\a071 \\[2pt]
13 &            8\a192 &           2\a883 & 35.1929 & 118 &  17 &            5\a767 \\[2pt]
14 &           16\a384 &           5\a425 & 33.1116 & 128 &  10 &           10\a851 \\[2pt]
15 &           32\a768 &          10\a218 & 31.1829 & 144 &  16 &           20\a437 \\[2pt]
16 &           65\a536 &          19\a275 & 29.4113 & 157 &  13 &           38\a551 \\[2pt]
17 &          131\a072 &          36\a403 & 27.7733 & 174 &  17 &           72\a807 \\[2pt]
18 &          262\a144 &          68\a835 & 26.2585 & 195 &  21 &          137\a671 \\[2pt]
19 &          524\a288 &         130\a306 & 24.8539 & 217 &  22 &          260\a613 \\[2pt]
20 &       1\a048\a576 &         246\a912 & 23.5474 & 238 &  21 &          493\a825 \\[2pt]
21 &       2\a097\a152 &         468\a345 & 22.3324 & 261 &  23 &          936\a691 \\[2pt]
22 &       4\a194\a304 &         889\a180 & 21.1997 & 281 &  20 &       1\a778\a361 \\[2pt]
23 &       8\a388\a608 &      1\a689\a686 & 20.1426 & 309 &  28 &       3\a379\a373 \\[2pt]
24 &      16\a777\a216 &      3\a213\a595 & 19.1545 & 324 &  15 &       6\a427\a191 \\[2pt]
25 &      33\a554\a432 &      6\a116\a464 & 18.2285 & 342 &  18 &      12\a232\a929 \\[2pt]
26 &      67\a108\a864 &     11\a650\a326 & 17.3603 & 364 &  22 &      23\a300\a653 \\[2pt]
27 &     134\a217\a728 &     22\a207\a183 & 16.5456 & 397 &  33 &      44\a414\a367 \\[2pt]
28 &     268\a435\a456 &     42\a356\a936 & 15.7792 & 427 &  30 &      84\a713\a873 \\[2pt]
29 &     536\a870\a912 &     80\a843\a162 & 15.0582 & 449 &  22 &     161\a686\a325 \\[2pt]
30 &  1\a073\a741\a824 &    154\a390\a110 & 14.3787 & 466 &  17 &     308\a780\a221 \\[2pt]
31 &  2\a147\a483\a648 &    295\a010\a311 & 13.7375 & 486 &  20 &     590\a020\a623 \\[2pt]
32 &  4\a294\a967\a296 &    564\a030\a162 & 13.1324 & 508 &  22 &  1\a128\a060\a325 \\[2pt]
33 &  8\a589\a934\a592 & 1\a078\a910\a229 & 12.5602 & 539 &  31 &  2\a157\a820\a459 \\[2pt]
34 & 17\a179\a869\a184 & 2\a064\a836\a489 & 12.0189 & 577 &  38 &  4\a129\a672\a979 \\[2pt]
35 & 34\a359\a738\a368 & 3\a953\a604\a722 & 11.5065 & 612 &  35 &  7\a907\a209\a445 \\[2pt]
36 & 68\a719\a476\a736 & 7\a573\a408\a217 & 11.0208 & 723 & 111 & 15\a146\a816\a435 \\[2pt]
37 &137\a438\a953\a472 &14\a513\a759\a431 & 10.5601 & 850 & 127 & 29\a027\a518\a863 \\[2pt]
\end{longtable}
\endgroup

\section{Discussion}

The terminal affine vector supplies a finite, algebraic certificate
for synchronous coalescence throughout a translated family. Its
quotient and remainder encode the block location, so a single block
contains the full pattern at a given depth. On positive blocks the
certificate also gives equal extended heights. The least-representative
ticker tape minimizes retention for this specific equivalence relation.

The no-splitting rule explains how successive partitions can be
constructed from earlier ones and proves that the fraction retained
cannot increase with depth. Determining the value of its limiting
fraction, or comparing terminal-vector classes with broader forms of
equal-height coalescence, remains open.

\begingroup
\small
\bibliographystyle{unsrt}
\bibliography{sn-bibliography}
\endgroup
\end{document}